\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,mathtools,booktabs,xcolor,geometry,hyperref,fancyhdr,tikz}
\usetikzlibrary{backgrounds}
\definecolor{ink}{HTML}{19384C}\definecolor{teal}{HTML}{13695F}\definecolor{gold}{HTML}{805119}
\definecolor{rulegray}{HTML}{A0ACAF}\definecolor{pale}{HTML}{E8F4F0}\definecolor{sand}{HTML}{F8ECD8}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=ink,citecolor=teal,pdftitle={Full Lines in Vertices of the Tristochastic Polytope}}
\newcommand{\ind}{\mathbf{1}}\newcommand{\z}{\mathbb Z}
\newcommand{\secname}[1]{\section*{\color{ink}#1}}

\newcommand{\squ}{\hfill$\square$}
\newcommand{\sw}[1]{\textcolor{gold}{\mathbf{#1}}}\newcommand{\hole}{\textcolor{teal}{\square}}
\newcommand{\figcap}[2]{\begin{center}\begin{minipage}{.94\textwidth}\small\textbf{Figure #1.} #2\end{minipage}\end{center}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\ax}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\begin{document}
\thispagestyle{plain}
{\LARGE\bfseries\color{ink}Full Lines in Vertices of the Tristochastic Polytope}\par
{\small Research draft\enspace$\cdot$\enspace November 2026}\par
\vspace{6pt}

\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000054}{\underline{Proofs and People project P000054}} to join the team or volunteer to coordinate it.\par}\medskip
\textbf{Abstract.} An $n\times n\times n$ array is tristochastic if its entries are nonnegative and every axis-parallel line sums to one. Answering a question of Linial, Luria and Trakhtman, we show that a line of a vertex can have all $n$ entries positive for every $n\ge4$. For each $n\ge5$ we construct an explicit vertex with six uniform lines, with at most two positive entries on every other line, and with all entries in $\{0,1/n,1-1/n,1\}$. Within this four-value class, six is the smallest possible positive number of full lines. The construction combines a partial Latin square with two empty cells and a Latin square of order $n-2$.
\secname{1. The question}
Let $\Delta_n$ be the polytope of tristochastic arrays. We index an entry $X_{r,c,s}$ by a row, a column and a symbol. Fixing any two of these coordinates specifies a \emph{line}. A line is \emph{full} if all its entries are positive, and \emph{uniform} if each entry is $1/n$. Define
\[
 M(n)=\max\{\,|\ell\cap\operatorname{supp}X| : X\text{ a vertex of }\Delta_n,\ \ell\text{ a line}\,\}.
\]
Linial, Luria and Trakhtman asked for $M(n)$ after observing lines of various support sizes among sampled vertices \cite[Section 4.1]{LLT}. The upper bound $M(n)\le n$ is immediate. The issue is whether a full line can survive at a vertex, whose entries must be uniquely determined by their support.

\textbf{Theorem 1.} \emph{We have $M(1)=M(2)=1$, $M(3)=2$, and $M(n)=n$ for every $n\ge4$. For every $n\ge5$, there is a vertex with exactly six full lines, two in each coordinate direction. All six are uniform. Its entries belong to $\{0,1/n,1-1/n,1\}$ and every other line has one or two positive entries.}

Fischer and Swart's order-four example in the proof of Proposition 14 has a full line of quarters in the third column of its first displayed slice \cite[p.~194]{FS}. For $n\ge5$, the second plane in the proof of their Proposition 20 has a line consisting of one zero and $n-1$ copies of $1/(n-1)$ \cite[pp.~199--200]{FS}. Thus their construction already gives $M(n)\ge n-1$. Theorem 1 closes the one-entry gap and attains the maximum in all three directions simultaneously.

The orders below four follow from standard facts. At order two the entries alternate between $t$ and $1-t$ according to the parity of $r+c+s$, so the two vertices are integral. At order three the two equivalence classes are represented by a Latin square and a fractional vertex with entries $0,1/2,1$ and a line with two positive entries \cite{FS,CPZ,IS,Tar}. Order one is immediate. The rest of the proof concerns $n\ge5$.

\newpage
\secname{2. Why there are six full lines}
Fix $n\ge3$ and write $t=1/n$. Suppose a tristochastic array $X$ only takes the values $0,t,1-t,1$. A line has one of three forms. Its positive entries are a single $1$, a pair $t,1-t$, or $n$ copies of $t$. The triples with value greater than $1/2$ therefore form a partial Latin square $H$. In this language, a partial Latin square is a set of triples with no repeated coordinate pair. Its unfilled cells are the row--column pairs missing from $H$.

\textbf{Proposition 2.} \emph{The number of full lines in such an array is divisible by three. If $X$ is a vertex and has any full line, then it has at least six. If it has exactly six, the two empty cells of $H$ are in distinct rows and columns. Their rows miss distinct symbols, and the two columns miss those symbols in the opposite order.}

\textit{Proof.} Each triple of $H$ covers one pair of each type. If $h=n^2-|H|$, there are exactly $h$ missing pairs of each type. These pairs specify exactly the full lines, giving $3h$ in total.

Suppose that $H$ extends to a Latin square $L$. Every new triple lies over an empty cell, whose line in $X$ is full. Thus the incidence array of $L$ is a feasible point supported on $\operatorname{supp}X$. If $h>0$, it differs from $X$. This rules out extremality. Whenever $Y\ne X$ is feasible and supported on $\operatorname{supp}X$, the line through $Y$ and $X$ extends a positive distance beyond $X$ within the polytope.

A partial square with one empty cell always completes. Indeed its missing row symbol and missing column symbol are the unique symbol used $n-1$ times. With two empty cells in the same row, the symbols missing from their columns are precisely the two symbols absent from that row, and filling them completes the square. The same holds with rows and columns exchanged. If the empty cells are in distinct rows and columns, the multisets of missing row symbols and missing column symbols agree, by counting each symbol. Filling succeeds whenever the missing symbols match at the two empty cells. Failure therefore requires distinct symbols and the crossed arrangement in Figure 1.\squ

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\node at (-2.45,1.54) {missing column symbols};
\node at (-2.85,1.12) {$b$};\node at (-1.88,1.12) {$a$};
\node at (-2.85,.72) {$c_0$};\node at (-1.88,.72) {$c_1$};
\node at (-3.72,.22) {$r_0$};\node at (-3.72,-.38) {$r_1$};

\draw[rulegray] (-3.33,-.67) rectangle (-1.39,.52);\draw[rulegray] (-2.36,-.67)--(-2.36,.52);\draw[rulegray] (-3.33,-.08)--(-1.39,-.08);
\node[text=teal] at (-2.85,.22) {$\square$};\node at (-1.88,.22) {$\bullet$};
\node at (-2.85,-.38) {$\bullet$};\node[text=teal] at (-1.88,-.38) {$\square$};
\node[anchor=west] at (-1.24,.22) {misses $a$};\node[anchor=west] at (-1.24,-.38) {misses $b$};
\begin{scope}[xshift=2.5cm,yshift=.15cm,every node/.style={circle,draw=ink,fill=white,font=\small,inner sep=2pt,minimum size=6.1mm}]
\node (r) at (-1.05,.62) {$r_0$};\node (c) at (0,1.02) {$c_0$};\node (b) at (1.05,.62) {$b$};
\node (u) at (1.05,-.46) {$r_1$};\node (v) at (0,-.86) {$c_1$};\node (a) at (-1.05,-.46) {$a$};
\draw[thick,teal] (r)--(c)--(b)--(u)--(v)--(a)--(r);
\end{scope}
\end{tikzpicture}
\end{center}
\figcap{1}{The two holes are squares. Dots represent filled cells. The six missing coordinate pairs form the cycle $r_0,c_0,b,r_1,c_1,a,r_0$. Every edge specifies one full axis-parallel line.}

\newpage
\secname{3. From two Latin squares to a feasible array}
Choose a partial Latin square $P$ with precisely the two holes in Figure 1, and again let $H$ be its filled triples. Call the six missing-pair lines \emph{exceptional}. Delete the two exceptional labels from each coordinate set, leaving ordinary row, column and symbol sets $R,C,S$. Let $Q$ be a Latin square of order $n-2$ on these sets. Let $T$ consist of the triples of $Q$ together with every point of the six exceptional lines. Set
\begin{equation}
 X=(1-t)\ind_H+t\ind_T,\qquad t=1/n.                                      \label{weights}
\end{equation}
On an exceptional line there are $n$ points of $T$ and none of $H$. Every other line meets $H$ once. It also meets $T$ once. For two ordinary fixed labels this is the Latin property of $Q$. With one exceptional label use its unique neighbour in the third part of the cycle. With two exceptional fixed labels forming a nonedge, use their unique common neighbour in the third part. These are all possibilities. Thus \eqref{weights} is tristochastic. An overlap $H\cap T$ receives weight one.

To test extremality, let $Y$ be any tristochastic array supported on $H\cup T$. Proving $Y=X$ suffices by the support criterion of Jurkat and Ryser \cite[Thm.~3.3]{JR}. On the line containing distinct $h\in H$ and $p\in T$ one has $Y_p=1-Y_h$. If $p,q\in T$ each share two coordinates with the same $h\in H\setminus T$, it follows that $Y_p=Y_q$. We write $p\sim q$ for such a step. This is the complementary-value argument used on two-point lines by Linial and Luria and by Linial, Luria and Trakhtman \cite{LL,LLT}.

\textbf{Lemma 3.} \emph{If one exceptional line in $Y$ is uniform, then all six are uniform.}

\textit{Proof.} Fix one exceptional label. In the resulting plane the two incident edges of the cycle specify a missing row and a missing column of $H$. Its remaining $n-1$ entries form a permutation between the other rows and columns. Each corresponding filled triple equates the $T$ entry in its row with the $T$ entry in its column, as in Figure 2. Together with their shared intersection this pairs the two entire exceptional lines. Continue around the cycle.\squ

\begin{center}
\begin{tikzpicture}[x=.48cm,y=.48cm]
\foreach \x in {0,...,5}{\fill[pale] (\x,0) rectangle +(1,-1);}
\foreach \y in {1,...,5}{\fill[pale] (0,-\y) rectangle +(1,-1);\fill[sand] (\y,-\y) rectangle +(1,-1);}
\foreach \j in {0,...,6}{\draw[rulegray!70,line width=.3pt] (\j,0)--(\j,-6) (0,-\j)--(6,-\j);}
\foreach \j in {0,...,5}{\node[font=\scriptsize] at (\j+.5,.43) {\j};\node[font=\scriptsize] at (-.43,-\j-.5) {\j};
\node[text=teal,font=\small\bfseries] at (\j+.5,-.5) {1};}
\foreach \j in {1,...,5}{\node[text=teal,font=\small\bfseries] at (.5,-\j-.5) {1};
\node[text=gold,font=\small\bfseries] at (\j+.5,-\j-.5) {5};}
\draw[teal,dashed,thick] (3.5,-.9)--(3.5,-3.1);\draw[teal,dashed,thick] (3.1,-3.5)--(.9,-3.5);
\node[anchor=west,align=left,font=\small,text width=5.8cm] at (7,-3) {The highlighted row and column of the plane are two of the six full lines. The filled triple at $(0,3,3)$ equates the entries at $(0,0,3)$ and $(0,3,0)$.};
\end{tikzpicture}
\end{center}
\figcap{2}{The plane $r=0$ of the order-six construction. Rows are columns $c$ of $P$ and columns are symbols $s$. Numbers denote $6X_{0,c,s}$ and blanks are zero.}

\newpage
\secname{4. A cyclic construction in every order $n\ge6$}
Use labels $0,\ldots,n-1$. In the cyclic Latin square $P(i,j)=i+j\pmod n$, delete the entries $(0,0,0)$ and $(3,n-2,1)$. In each of rows 1 and 2 interchange the symbols 0 and 1. In row $i$ the switches occur at columns $-i$ and $1-i$, in $\z_n$. They cancel in column $-1$, replace 1 by 0 in column 0, and replace 0 by 1 in column $-2$. We obtain the crossed arrangement with
\[
 (r_0,r_1)=(0,3),\qquad(c_0,c_1)=(0,n-2),\qquad(a,b)=(0,1).
\]
Write $R,C,S$ in increasing order and use the cyclic square on these ordered sets, given by
\begin{equation}
 Q(R_u,C_v)=S_{(u+v)\bmod(n-2)},\qquad 0\le u,v<n-2.                \label{cyclic}
\end{equation}
Thus $R=(1,2,4,\ldots,n-1)$, $C=(1,\ldots,n-3,n-1)$ and $S=(2,\ldots,n-1)$.
\[
P=\begin{pmatrix}
\hole&1&2&3&4&5\\ \sw0&2&3&4&5&\sw1\\2&3&4&5&\sw1&\sw0\\3&4&5&0&\hole&2\\4&5&0&1&2&3\\5&0&1&2&3&4
\end{pmatrix}
\hspace{1cm}
Q=\begin{array}{c|cccc}&1&2&3&5\\\hline
1&2&3&4&5\\2&3&4&5&2\\4&4&5&2&3\\5&5&2&3&4
\end{array}
\]
\figcap{3}{The two squares at $n=6$. The boxes are holes and the four bold symbols are the switched entries of $P$. Actual row and column labels are shown on $Q$.}

\textbf{Forcing the line $(0,0,*)$.} Put $t_s=Y_{0,0,s}$. Formula \eqref{cyclic} gives
\[
 Q(n-1,j)=j\quad(2\le j\le n-3),\qquad Q(i,1)=i\quad(4\le i\le n-1).
\]
In the first range the witness $(0,j,j)\in H$ gives $t_j=Y_{n-1,j,j}$. For $3\le j\le n-3$, the witness $(n-1,j,j-1)$ equates this with $Y_{n-1,j-1,j-1}$. Thus $t_2=\cdots=t_{n-3}$. In the second range $(i,0,i)\in H$ gives $t_i=Y_{i,1,i}$. For $4\le i<n-1$, $(i,1,i+1)$ equates this with $Y_{i+1,1,i+1}$. Thus $t_4=\cdots=t_{n-1}$.

Three chains join $t_0,t_1,t_2$ to $t_{n-1}$. Each starts at $(0,0,s)$, runs through the two indicated $T$ points, and ends at $(0,0,-1)$. The witnesses justify the three steps $\sim$, in order. Here $Q(1,-1)=-1$ and $Q(2,-1)=2$.
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{cll}\toprule
$s$&Intermediate points of $T$&Witnesses in $H$\\\midrule
0&$(1,-2,0),\ (1,-1,-1)$&$(1,0,0),\ (1,-2,-1),\ (0,-1,-1)$\\
1&$(0,1,0),\ (-1,1,-1)$&$(0,1,1),\ (-1,1,0),\ (-1,0,-1)$\\
2&$(2,-1,2),\ (0,-1,0)$&$(2,0,2),\ (2,-1,0),\ (0,-1,-1)$\\\bottomrule
\end{tabular}\end{center}
The ranges and chains include all indices, also at $n=6$ when the two ranges are $\{2,3\}$ and $\{4,5\}$. Their common value is $1/n$ by the line sum. Lemma 3 now forces all six exceptional lines in every $Y$ with this support.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,pt/.style={draw=teal,rounded corners=2pt,fill=pale,inner sep=3.6pt,font=\small}]
\node[pt] (t0) at (0,0) {$(0,0,0)$};
\node[pt] (t1) at (3.05,0) {$(1,4,0)$};
\node[pt] (t2) at (6.1,0) {$(1,5,5)$};
\node[pt] (t3) at (9.15,0) {$(0,0,5)$};
\draw[thick,ink] (t0)--node[above=2pt,font=\scriptsize,text=gold]{$(1,0,0)$}(t1);
\draw[thick,ink] (t1)--node[above=2pt,font=\scriptsize,text=gold]{$(1,4,5)$}(t2);
\draw[thick,ink] (t2)--node[above=2pt,font=\scriptsize,text=gold]{$(0,5,5)$}(t3);
\end{tikzpicture}
\end{center}
\figcap{4}{The first chain in the table at $n=6$. Boxes are points of $T$. Each edge label is the point of $H$ whose two line sums force its endpoints to have equal weight.}

\newpage
\secname{5. Extremality and the order-five example}
\textbf{Determining the remaining entries for $n\ge6$.} It suffices to determine all points of $Q$. Then the cell line $(i,j,*)$ fixes the value on every filled triple of $P$. For $i=1,2$ and $1\le j\le n-3$ the two squares agree, with $Q(i,j)=P(i,j)=i+j$. They also agree for $4\le i\le n-1$ and $j=n-1$, with common symbol $i-1$. These overlaps have weight one. The $Q$ entries in column $n-1$ of rows 1 and 2 were already determined by the table on the previous page.

For $4\le i\le n-1$ and $1\le j\le n-3$, formula \eqref{cyclic} gives
\[
 Q(i,j)=\begin{cases}i+j-1&i+j\le n,\\ i+j+1-n&i+j\ge n+1.\end{cases}
\]
In the first case $Q(i,j)=P(i,j-1)$, in the second $Q(i,j)=P(i,j+1)$. Pass to that filled triple along its row--symbol line and then to the $T$ entry in its cell. This gives equal $Y$ values in the two indicated cells of $T$. Continue left when $i+j\le n$, or right when $i+j\ge n+1$. The inequality persists until reaching column $0$ or $n-2$, where the $T$ point lies on an exceptional line. This fixes each of these $Q$ entries at $1/n$. Thus $Y=X$, proving extremality.

\textbf{Order five.} The same two-hole construction works with the following pair. Rows and columns of $P$ are numbered in order from zero. Here $(r_0,r_1)=(0,1)$, $(c_0,c_1)=(0,2)$ and $(a,b)=(0,3)$.
\[
 P=\begin{pmatrix}
 \hole&1&2&3&4\\1&0&\hole&4&2\\2&3&4&0&1\\0&4&1&2&3\\4&2&3&1&0
 \end{pmatrix}
 \qquad
 Q=\begin{array}{c|ccc}
 &1&3&4\\\hline 2&1&2&4\\3&2&4&1\\4&4&1&2
 \end{array}
\]
For this example abbreviate $(i,j,k)$ by $ijk$. Each row below lists three equality steps and the three filled triples that justify them. Together they put $000,001,002,003,004$ in a single equality class.
\begin{center}\small
\begin{tabular}{ll}\toprule
Points of $T$ & Witnesses in $H$\\\midrule
$000\sim320\sim121\sim001$&$300,321,101$\\
$121\sim341\sim244\sim004$&$321,241,044$\\
$244\sim124\sim133\sim003$&$224,134,033$\\
$003\sim030\sim232\sim002$&$033,230,202$\\\bottomrule
\end{tabular}\end{center}
The common value is $1/5$, so Lemma 3 fixes all exceptional entries. Among the nine points of $Q$, $431\in H\cap T$ must have value one. The following pairs fix the remaining eight, with witnesses in parentheses.
\[
\begin{array}{llll}
211\sim001\ (011)&442\sim122\ (142)&334\sim124\ (134)&414\sim334\ (314)\\
232\sim002\ (202)&244\sim004\ (044)&341\sim211\ (241)&312\sim334\ (314).
\end{array}
\]
Again $Y=X$. This completes the proof of Theorem 1. Combined with Proposition 2, it proves that six is the minimum positive number of full lines for vertices in the four-value class in every order $n\ge5$.\squ

\newpage
\secname{6. A second proof of the single-line bound}
For $n\ge6$ there is also a short proof of $M(n)=n$ using five doubly stochastic slices. It gives two intersecting uniform lines. Here all indices are in $\z_n$, $P_j$ is the permutation matrix of $i\mapsto i+j$, and $t=1/n$.

The first slice $A$ has entry $t$ everywhere in row 0 and column 0, entry $1-t$ at $(i,i)$ for $i\ne0$, and zero elsewhere. Its desired shape is the one in Figure 2. Make a permutation matrix $S$ from $P_2$ by exchanging the images of rows 0 and $-2$. For the four additional slices take
\[
\begin{aligned}
 B&=tP_0+(1-t)P_{-1}, & D&=tP_2+(1-t)P_1,\\
 C&=(1-2t)S+2tP_4,     & E&=tP_2+(1-t)P_3 .
\end{aligned}
\]
The five slices are doubly stochastic. Their sum is at most one entrywise, as can be checked by the offset $j-i$ of a position $(i,j)$. The offsets $-1,0,1,2,3,4$ are distinct.
\begin{center}\small
\begin{tabular}{cp{.77\textwidth}}\toprule
Offset & Contributions to the sum\\\midrule
$0$ & Off the centre, $A+B=1$. At the centre, $A+B+C=1$.\\
$-1,1,3$ & One slice gives $1-t$ and $A$ gives at most $t$.\\
$2$ & An unchanged position of $S$ gives $(1-2t)+t+t=1$. Each of the two removed positions gets $3t$.\\
$4$ & At $(-2,2)$ the two permutations of $C$ coincide, giving one. Elsewhere the sum is at most $3t$.\\
Other & Only $A$ can contribute.\\\bottomrule
\end{tabular}\end{center}
With $J$ the all-ones matrix, the residual $J-A-B-C-D-E$ has row and column sums $n-5$. Divide it by $n-5$ and use $n-5$ copies of this quotient for the remaining slices. This completes a point of $\Delta_n$. A position where the five original slices sum to one is \emph{saturated}. The remaining slices vanish at such a position throughout the face determined by the support.

Now take any point in this face, using the same letters for its named slices. The support of $B$ is contained in two adjacent cyclic shifts, whose union is a single alternating cycle. The row and column equations force a common value $b$ on $P_0$ and $1-b$ on $P_{-1}$. The same argument applies within $D$ and $E$ on their own pairs of shifts.

Saturation at $(i,i)$ for $i\ne0$ gives $A_{ii}=1-b$, so $A_{i0}=A_{0i}=b$ and $A_{00}=1-(n-1)b$. Saturation at $(0,1)$ and $(0,3)$ fixes the coefficients on $P_2$ in $D$ and $E$ at $b$. At the saturated position $(2,4)$ this leaves $C_{24}=1-2b$. Column 4 of $C$ is supported on rows 0 and 2, giving $C_{04}=2b$. Row 0 of $C$ is supported on columns 0 and 4, giving $C_{00}=1-2b$. The centre is saturated, so
\[
            1=A_{00}+B_{00}+C_{00}
              =1-(n-1)b+b+1-2b=2-nb .
\]
Thus $b=1/n$. Both the first row and first column of $A$ are uniform at every point of this nonempty face, and hence at any of its vertices. A vertex of a face is a vertex of $\Delta_n$.\squ

\newpage
\secname{7. An interpretation in terms of multi-Latin squares}
For a positive integer $k$, a $k$-Latin square of order $n$ records a multiset of $k$ symbols in each cell. Each symbol occurs exactly $k$ times in every row and column. Such a square is \emph{non-separable} if it cannot be written as a cellwise multiset union of two squares of smaller positive indices. Cavenagh, Hämäläinen, Lefevre and Stones construct non-separable $k$-Latin squares of every order $n\ge k+2$ for $k\ge3$ \cite{CHLS}. In their order-$(k+2)$ construction two cells contain all $k$ symbols of a distinguished $k$-set. Their proof of Lemma 4.1 forces symbols in a cell by following their other occurrences, a useful parallel to the equality steps here.

\textbf{Corollary 4.} \emph{For every $n\ge5$ there is a non-separable $n$-Latin square of order $n$ in which exactly two cells contain every symbol once.}

\textit{Proof.} Multiply the vertex $X$ of Theorem 1 by $n$ and use $nX_{r,c,s}$ as the multiplicity of $s$ in cell $(r,c)$. The two full row--column lines give exactly the cells asserted. A decomposition with indices $k$ and $n-k$, for $0<k<n$, would express $X$ as a convex combination of the two normalized incidence arrays. By extremality, each normalized array equals $X$, so $kX$ has integral entries. An entry equal to $1/n$ makes this impossible.\squ

The four-value description concerns the distribution of mass along a full line. More generally, Yu's constructions for three-way transportation polytopes with unit line sums realize arbitrary vertex denominators using sparse lines \cite{Yu}.

\textbf{Verification and provenance.} The proofs above use only the line equations and the cited small-order classification. The accompanying Python script rebuilds the primary construction over the integers and checks its line sums and an extremality certificate. It joins the two entries on every two-point line. In the tested examples all fractional entries are in one connected component. Its two classes have complementary values, and a full line in one class fixes that class at $1/n$. The script was run for every $5\le n\le100$. The proposed constructions, proofs, figures and draft were developed with OpenAI ChatGPT in response to the submitter's questions. Independent mathematical review is invited.

\begingroup\small
\renewcommand{\refname}{References}

\endgroup

\begin{thebibliography}{99}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{CHLS} N. Cavenagh, C. Hämäläinen, J. G. Lefevre and D. S. Stones, \doi{10.1016/j.disc.2010.06.026}{Multi-latin squares}, \emph{Discrete Math.} \textbf{311} (2011), 1164--1171.
\bibitem{CPZ} H. Chang, V. E. Paksoy and F. Zhang, \doi{10.1215/20088752-3605195}{Polytopes of stochastic tensors}, \emph{Ann. Funct. Anal.} \textbf{7} (2016), 386--393.
\bibitem{FS} P. Fischer and E. R. Swart, \doi{10.1016/0024-3795(85)90075-8}{Three dimensional line stochastic matrices and extreme points}, \emph{Linear Algebra Appl.} \textbf{69} (1985), 179--203.
\bibitem{IS} B. Im and J. D. H. Smith, \doi{10.4134/JKMS.j220182}{Cross-intercalates and geometry of short extreme points in the Latin polytope of degree 3}, \emph{J. Korean Math. Soc.} \textbf{60} (2023), 91--113.
\bibitem{JR} W. B. Jurkat and H. J. Ryser, \doi{10.1016/0021-8693(68)90045-8}{Extremal configurations and decomposition theorems. I}, \emph{J. Algebra} \textbf{8} (1968), 194--222.
\bibitem{LL} N. Linial and Z. Luria, \doi{10.1007/s00454-013-9554-5}{On the vertices of the $d$-dimensional Birkhoff polytope}, \emph{Discrete Comput. Geom.} \textbf{51} (2014), 161--170.
\bibitem{LLT} N. Linial, Z. Luria and M. Trakhtman, \ax{2604.09290}{More vertices of the tristochastic polytope}, arXiv:2604.09290 (2026).
\bibitem{Tar} A. A. Taranenko, \ax{2502.09149}{Enumeration and constructions of vertices of the polytope of polystochastic matrices}, arXiv:2502.09149 (2025).
\bibitem{Yu} X. Yu, \href{https://optimization-online.org/?p=37298}{A sharp local threshold for integer feasibility in three-way transportation polytopes}, Optimization Online preprint (2026).
\end{thebibliography}
\end{document}